\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cF}{\mathcal F}
\newcommand{\occ}{\mathcal O}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ee}{\mathrm e}

\title{Exterior contact of the faster type in the two-type Richardson model}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In two-type Richardson growth on $\Z^d$, $d\ge 3$, started from adjacent
seeds with rates $1$ and $\lambda>1$, let $J(t)$ count fast sites adjacent
to the infinite vacant component. We bound the probability that the fast
type reaches distance $R$ yet has little contact with this component
during an initial time interval of length $aR$, where
$a=(\log 2)/(256d\lambda)$. Let $\tau_R$ be the first time the fast
type reaches $\ell^\infty$-distance $R$ from its seed. For
$0<\alpha<(d-1)/(d+1)$ and $\theta=\alpha(d+1)/(d-1)$, the probability
that $\tau_R<\infty$ and $\int_0^{aR\wedge\tau_R}J(t)\dd t\le aR^{1+\alpha}$
is at most $C\exp(-cR^{1-\theta})$. For $\theta<\gamma<1$, the joint
probability of reaching $R$ and spending at least $R^\gamma$ units of
time in $[0,aR]$ with $J(t)\le R^\alpha$ is at
most $C\exp(-cR^\xi)$, where
$\xi=\min\{(\gamma-\theta)/2,(\gamma-\alpha)/4\}$.
An adaptive acceleration of the fast type produces a chain of overlapping
cubes in which the fast boundary separates the two ends. A change of
measure on exterior infections alone controls the cost of the acceleration.
\end{abstract}

\section{Introduction}

For a growing infection to reach a distant site, it must retain access
to the unbounded vacant region while the occupied set is still near its
starting point. A single ancestral path certifies this access but gives
only one point of contact at each time. We ask how often the faster of
two competing infections can have only a few such points on its way to
a prescribed distance. The question concerns the size of the contact set
even when its points are widely separated.

\subsection{The model and the estimates}

On the nearest-neighbor graph of $\Z^d$, color $0$ weak and $o=e_1$ fast
at time zero. All other sites are vacant. Each directed edge from an
occupied site to a vacant site transmits the color of its tail at rate
$1$ for a weak tail and $\lambda$ for a fast tail, with independent
exponential clocks. Occupation and color are permanent. We take
right-continuous states and write $\PP$ for the law from these two seeds.

Let $\occ(t)$ be the set of occupied sites and put
\[
 Q_u(x)=\{z\in\Z^d:\|z-x\|_\infty\le u\}.
\]
Almost surely $\occ(t)$ is finite at every finite time
(Lemma~\ref{lem:confinement}). The complement of a lattice cube is
connected for $d\ge2$. Indeed, keeping one coordinate outside the cube,
one can move all the others above their upper faces and then move the
first coordinate as well. Every infinite vacant component meets the
complement of any cube containing $\occ(t)$. Thus there is exactly one
infinite vacant component, which we call the \emph{exterior} $E(t)$.
A \emph{tip} is a fast site with a neighbor in $E(t)$. Let $J(t)$ be
the number of tips, counting each site once irrespective of the number
of its exterior neighbors. For a threshold $m$ put
\[
 V_m(t)=\int_0^t\ind_{\{J(s)\le m\}}\dd s .
\]
For an integer $R\ge1$ let
\[
 \tau_R=\inf\{t\ge0:\text{there is a fast site }x\text{ at }t
                          \text{ with }\|x-o\|_\infty=R\}.
\]
We use $\inf\varnothing=\infty$ and $s\wedge t=\min\{s,t\}$.
Throughout the paper we fix
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 d\ge3,\qquad \lambda>1,\qquad 0<\alpha<\frac{d-1}{d+1},\\
 \theta=\frac{d+1}{d-1}\alpha,\qquad
 a=\frac{\log 2}{256d\lambda},\qquad T=aR .
 \end{gathered}
\end{equation}

\begin{theorem}[Integrated exterior contact]\label{thm:integral}
There are constants $c,C>0$ depending only on $d,\lambda,\alpha$ such
that for every integer $R\ge1$,
\begin{equation}\label{eq:integral}
 \PP\left(\tau_R<\infty,\,
      \int_0^{T\wedge\tau_R}J(t)\dd t\le T R^\alpha\right)
 \le C\exp\bigl(-cR^{1-\theta}\bigr).
\end{equation}
In particular, for $\theta<\beta<1$ the estimate holds with exponent
$\eta=\min\{1-\beta,(\beta-\alpha)/2\}$ in place of $1-\theta$.
\end{theorem}

\begin{theorem}[Time with few tips]\label{thm:time}
Let $\theta<\gamma<1$ and set
\[
 \xi=\min\left\{\frac{\gamma-\theta}{2},\frac{\gamma-\alpha}{4}\right\}.
\]
There are constants $c,C>0$ depending only on $d,\lambda,\alpha,\gamma$
such that for every integer $R\ge1$,
\begin{equation}\label{eq:time}
 \PP\bigl(\tau_R<\infty,\ V_{R^\alpha}(T)\ge R^\gamma\bigr)
 \le C\exp\bigl(-cR^\xi\bigr).
\end{equation}
In particular, the probability in \eqref{eq:time} is
$O(R^{-(\gamma-\theta)/2})$ as $R\to\infty$.
\end{theorem}

Both estimates are for joint events. The fast type may first reach
distance $R$ arbitrarily long after $T$, and its eventual population
may be finite. The time bound controls the total duration of all visits
to $\{J\le R^\alpha\}$, including visits separated by long periods of
growth. We also obtain a lower-tail estimate for the number of fast
infections entering the exterior (Corollary~\ref{cor:births}).

\subsection{Relation to earlier work}

The question of coexistence asks whether both types can occupy infinitely
many sites with positive probability. H\"aggstr\"om and Pemantle
\cite{HP} ruled out coexistence for all but at most countably many rate
ratios. For competition at different speeds, Garet and Marchand
\cite[Theorem~1.2]{GM} bounded the probability of a large cylindrical
shadow of the faster infection at a fixed time together with survival of
the slower infection. Our estimates concern small exterior contact over
time and impose a finite reach condition on the faster infection.

In dimension two, Amir, Elboim and Kozma \cite{AEK} proved absence of
coexistence for unequal rates. Their Proposition~1.2 bounds the joint
probability that the faster type survives and that its boundary diameter
stays small throughout a time interval. We adapt their method of accelerating
the faster infection when its boundary is small and comparing the resulting
probabilities \cite[Section~3]{AEK}. Two issues arise for the present
estimates. A few tips may have large diameter, so a lower bound on
diameter alone gives little information about their number. Also, even a
single tip is consistent with many fast edges leading into finite vacant
components. Changing the rates on all fast edges and observing all
infections would charge for those edges too.

\subsection{The scale of the argument}

Consider an interval of length $H$ and a threshold $m$ for the number of
tips. We accelerate the fast type by a factor $1+\delta$ while $J\le m$,
up to a total of $L$ units of such time. Suppose the ordinary process
has a tip at time $H$. Its ancestry, extended into the exterior, supplies
a path along which to compare the two processes. In Section~\ref{sec:geometry}
we show that, outside an event of small probability, a time advantage of
order $r$ allows us to thicken a portion of this path into a chain of
cubes of radius $r$ free of weak sites. One end is fast and the other
lies in the exterior. Removing the
tips must disconnect the ends, which requires at least a constant times
$r^{d-1}$ sites, independently of the shape or length of the path.

For the integrated contact estimate we take $r$ of order $m^{1/(d-1)}$
and $\delta$ of order $r/L$. In Section~\ref{sec:likelihood} we record
only infections that enter the exterior. This bounds the logarithm of
the second moment of the likelihood ratio by a constant times
\[
       \delta^2 mL \asymp \frac{mr^2}{L}
                    \asymp \frac{m^{(d+1)/(d-1)}}{L}.
\]
Here and below $\asymp$ denotes comparability up to positive constants.
For $m$ of order $R^\alpha$, the resulting time scale is $R^\theta$.
In Section~\ref{sec:integral} we use deterministic intervals of this
length to prove Theorem~\ref{thm:integral}. For Theorem~\ref{thm:time}
we restart when $V_m$ crosses successive levels (Section~\ref{sec:time}).
A higher moment estimate lets us retain the probability of
contact at the same terminal time in every step of the iteration.

\section{Construction, confinement and finite reach}\label{sec:construction}

We will also start the process from an arbitrary finite coloring.
Call a directed edge \emph{active} if its tail is occupied and its head
vacant. Assign independent mean-one exponential variables $X_e$ to the
directed edges. From the birth of its tail, edge $e$ accumulates the
integral of its transmission rate until this integral reaches $X_e$.
The attempt then succeeds if the head is still vacant. For comparison
purposes we can continue the integral after occupation of the head to
define a potential attempt time. Initial sites have birth time zero.

We allow a common positive multiplier of the fast rates, determined by
the history of births and their transmitting edges. The multipliers used
below are constant between births except for a possible switch at a time
known if no further birth intervenes. At a stage beginning at time $u$,
let $\rho_e(s)$ denote the active rates along this continuation without
births. Given independent unit exponential residual thresholds, the
probability of no birth through $v\ge u$ is
\begin{equation}\label{eq:race}
       \exp\left(-\int_u^v\sum_{e\ \text{active}}\rho_e(s)\dd s\right).
\end{equation}
Multiplication by $\rho_e(v)$ gives the density of a birth at $v$ with
transmitting edge $e$. Conditional on this time and mark, each surviving
threshold is constrained only to exceed its accumulated hazard.
Subtracting those hazards leaves independent unit exponentials.
Newly active edges have fresh thresholds. This constructs the process
inductively up to any explosion and excludes simultaneous active attempts
almost surely.

\begin{lemma}[Confinement]\label{lem:confinement}
For rates bounded by $2\lambda$ there is almost surely no explosion from
any finite coloring. From any coloring supported in $Q_{R/4}(o)$ the
probability of leaving $Q_{R/2}(o)$ by time $T$ is at most $C\exp(-cR)$.
From the two original seeds the same bound holds for leaving $Q_{R/4}(o)$
by time $T$. The constants $c,C>0$ depend only on $d,\lambda$.
\end{lemma}

\begin{proof}
Each birth has a transmitting parent. Its ancestry forms a simple path
from an initial site, with strictly increasing birth times. A prefix of
$n$ edges traversed by time $s$ has threshold sum at most $2\lambda s$.
For each fixed simple path the thresholds are independent. Using
$\EE\exp(-4dX_e)=(1+4d)^{-1}$ and summing over at most $(2d)^n$ paths
from one root, we bound the probability of such a prefix by
\[
       \exp(8d\lambda s)\left(\frac{2d}{1+4d}\right)^n
       \le \exp(8d\lambda s)2^{-n}.
\]
Infinitely many births by time $s$ require unbounded path lengths from
finitely many roots. Letting $n\to\infty$ and taking a union over integer
$s$ proves nonexplosion. At $s=T$, the exponential prefactor is
$2^{R/32}$. Either exit requires at least $\lfloor R/8\rfloor$ steps for
large $R$, since the original roots are within distance one of $o$.
Summing over at most $O(R^d)$ roots and enlarging $C$ for bounded $R$
proves both estimates.
\end{proof}

Let $\cF_t$ record all birth times and transmitting edges through $t$.
The ordinary process restarts from its current coloring given this
history at a deterministic time or at the first time $V_m$ reaches a
fixed positive level, capped at a deterministic horizon. Indeed, one
may split the wait in \eqref{eq:race} at a known time and use the same
residual law conditional on no intervening birth. At each stage the next
level crossing in the absence of a birth is known or infinite, since
$V_m$ then has slope zero or one. A tie with a birth has probability
zero by the density in \eqref{eq:race} and a countable union over stages.
The same splitting argument applies at a switch of the multiplier.

For the original process define
\[
       D=\{\occ(T)\subset Q_{R/4}(o)\},\qquad F_t=\{J(t)>0\}.
\]
Permanence gives confinement throughout $[0,T]$ on $D$. We shall use
the pathwise implication
\begin{equation}\label{eq:reach}
 D\cap\{\tau_R<\infty\}
 \quad\subset\quad
 \{\tau_R>T\}\cap\{J(s)>0\text{ for all }0\le s\le T\}.
\end{equation}
Indeed, follow the fast ancestry to a first hitting site at $\tau_R$.
At each $s\le T$ its occupied sites form a nonempty proper prefix.
The vacant suffix leads outside $Q_{R/4}(o)$, where all sites are vacant
and connected to infinity. The last site of the prefix is therefore a
tip. We will apply \eqref{eq:reach} before estimating probabilities,
so no restart requires conditioning on future reach.

\section{Acceleration and the number of tips}\label{sec:geometry}

Fix a coloring supported in $Q_{R/4}(o)$ and denote the ordinary law
from this coloring by $P$. The estimates in this section and the next
are uniform in the coloring. The constants $c,C>0$ may change from
line to line and depend only on $d,\lambda$. Choose parameters satisfying
\begin{equation}\label{eq:interval}
 \begin{gathered}
   0<L\le H\le T,\qquad m\ge1,\qquad
   r=\left\lceil(20dm)^{1/(d-1)}\right\rceil<R/4,\\
   g\ge 8dr,\qquad \delta=\frac{32g}{L}\le\frac14 .
 \end{gathered}
\end{equation}
Here $g$ bounds the time needed to cross a cube from its center or to
reach its center from any of its sites. We allow $g$ to exceed $8dr$ to
control the probability that some crossing takes longer.

On each history put $V=V_m$ and define
\begin{equation}\label{eq:FG}
       F=F_H=\{J(H)>0\},\qquad G=F\cap\{V(H)<L\}.
\end{equation}
Under the modified law $P_+$, every active fast edge has rate $\lambda k(s)$
at time $s$, where
\begin{equation}\label{eq:multiplier}
       k(s)=1+\delta\ind_{\{J(s-)\le m,\ V(s)<L\}}.
\end{equation}
Weak edges retain rate one. The rule is evaluated on the modified
process's own history. Couple the two processes by using the same $X_e$
and denote modified quantities in the coupling by a subscript $+$.
The clock for the modified fast type is
\begin{equation}\label{eq:clock}
 A(t)=\int_0^t k_+(s)\dd s=t+\delta\min\{V_+(t),L\}.
\end{equation}
The identity follows from continuity of $V_+$ and its derivative almost
everywhere. We continue both processes beyond $H$, so $A$ is a strictly
increasing continuous bijection of $[0,\infty)$ onto itself.

\begin{lemma}[Comparison in two time scales]\label{lem:comparison}
At physical time $s$, every modified weak site is ordinary weak. If
$A(s)\ge u$, every site that is ordinary fast by time $u$ is modified
fast by physical time $s$.
\end{lemma}

\begin{proof}
Keep ordinary time fixed and express modified birth times first in
physical time and then in the clock $A$. In physical time the modified
potential attempt durations from the birth of the tail are at most
$X_e/\lambda$ for fast edges and equal to $X_e$ for weak edges. In the
clock $A$ they equal $X_e/\lambda$ for fast edges, while for a weak edge
with tail born at physical time $b$ the duration is
$A(b+X_e)-A(b)\ge X_e$.

In either comparison order the ordinary fast births and the modified
weak births together, grouping equal times. Inductively, an ordinary
fast birth implies modified fast occupation by the same comparison
time, and a modified weak birth implies ordinary weak occupation by
that time. The roots agree. For an ordinary fast birth at $u$, its
parent was modified fast by the parent's ordinary birth time. Hence
the corresponding modified attempt is due by $u$. If the target is
not modified fast by $u$, a modified weak capture must have preceded
the attempt strictly, since active ties are excluded. Induction would
give an ordinary weak capture before $u$, a contradiction.

For a modified weak birth at $u$, the parent was ordinary weak by its
modified birth time, so the ordinary weak attempt is due by $u$.
Failure of ordinary weak occupation by $u$ would require a strictly
earlier ordinary fast capture. This would give a modified fast capture
before $u$, again a contradiction. Both arguments use only strictly
earlier births, and nonexplosion makes the induction valid. Taking the
weak inclusion in physical time and the fast inclusion in the clock $A$
proves the lemma.
\end{proof}

The next deterministic estimate gives a bound independent of how often
a path of cube centers turns or approaches itself.

\begin{lemma}[Separation in a chain of cubes]\label{lem:cubes}
Let $r\ge1$ be an integer and $p=2r+1$. Suppose $z_0,\ldots,z_\ell$
are lattice sites with consecutive sites nearest neighbors. Deleting
fewer than $p^{d-1}/(10d)$ vertices from
$\bigcup_{i=0}^\ell Q_r(z_i)$ leaves a walk in the union from the first
cube to the last.
\end{lemma}

\begin{proof}
In a single cube take two independent uniform sites. Join them by
changing the coordinates of the first to those of the second, in order,
by unit steps. During stage $i$, the other $d-1$ coordinates are
independent uniform coordinates drawn from the two endpoints. To visit
a given vertex during this stage, all those coordinates must match.
The probability of visiting the vertex, including stage endpoints, is
thus at most $d/p^{d-1}$ over the whole walk.

By a union bound the walk avoids all deletions with probability greater
than $9/10$. If $w_j$ are the sizes of the remaining components in
the cube divided by $p^d$, avoidance implies that the two endpoints
lie in a common component. Hence
\[
        \frac9{10}<\sum_j w_j^2\le\max_j w_j,
\]
where we used $\sum_j w_j\le1$. Consecutive cubes overlap in
$(p-1)p^{d-1}>p^d/5$ sites. The components of size greater than
$9p^d/10$ in the two cubes must intersect, since their complements
in the respective cubes have total size less than $p^d/5$. Joining
these components along the sequence proves the claim.
\end{proof}

\begin{proposition}[Contact at the end of an interval]\label{prop:couple}
Under \eqref{eq:interval} the coupling satisfies
\begin{equation}\label{eq:coupled}
       P(F)\le P_+(G)+\varepsilon,\qquad
       \varepsilon=C\exp(-cR)+CR^d\exp(-cg).
\end{equation}
\end{proposition}

\begin{proof}
We first specify an event on which all the geometric comparisons will
hold simultaneously. Require both processes to stay in $Q_{R/2}(o)$
through $H$. By Lemma~\ref{lem:confinement} this costs at most
$C\exp(-cR)$ in failure probability. For each $z\in Q_R(o)$ and
$x\in Q_r(z)$, choose a shortest path in each direction between $z$
and $x$ by changing coordinates in order. Require the sum of thresholds
on each path to be at most $g$. A path has at most $dr$ edges, so by
$\EE\exp(X_e/2)=2$ its failure probability is at most
\[
       2^{dr}\exp(-g/2)
       \le \exp\bigl(-(\tfrac12-\tfrac{\log 2}{8})g\bigr).
\]
There are at most $2(2R+1)^d(2r+1)^d$ paths. Since $r\le g/(8d)$, we
can absorb the polynomial in $r$ into the exponential. The total failure
probability is bounded by $\varepsilon$ in \eqref{eq:coupled}.

On this event, in either process, occupation at the start of a chosen
path by time $s$ implies occupation at its end by $s+g$. Indeed, each
successive site is already occupied or is reached within the next edge
threshold, since all rates are at least one regardless of color.
In particular, each directed edge starting in $Q_R(o)$ is itself a
chosen path and has threshold at most $g$.

\smallskip
\noindent\emph{The path from a terminal tip.}
Assume $F$ for the ordinary process. Choose an ordinary tip $v$ at $H$
and an exterior neighbor $w$. Extend the fast ancestry ending at $v$
by a vacant path in $E(H)$ starting at $w$ and ending when it first
reaches distance $R$ from $o$. Such a path exists by confinement and
the definition of the exterior. Lemma~\ref{lem:comparison} makes $v$
modified fast at $H$ and excludes modified weak sites on the extension.
Its endpoint is in the modified exterior by confinement. The last
modified fast vertex from $v$ onward is followed by a vacant suffix
leading to the exterior. Thus $F_+$ holds. Also, the ordinary birth
time of $v$ is strictly greater than $H-g$, since otherwise $w$ would
be occupied by $H$.

\smallskip
\noindent\emph{A chain free of weak sites.}
Fix any time $t$ with
\begin{equation}\label{eq:eligible}
         0\le t\le H-4g,\qquad V_+(t)\ge L/2 .
\end{equation}
On the ancestry from its root to $v$ let $y$ be the first site born
at or after $t+2g$ in the ordinary process. Such a site exists because
$v$ was born after $H-g\ge t+3g$. The predecessor of $y$ was born
before $t+2g$, so the edge bound puts the birth of $y$ at or before
$t+3g$.

Take as centers all successive sites from $y$ through $v$ to the
endpoint of the extension. Every center $z$ was ordinary vacant at
$t+g$. Propagation toward $z$ therefore implies that all of $Q_r(z)$
was ordinary vacant at $t$. By Lemma~\ref{lem:comparison} the union
of these cubes contains no modified weak sites at $t$.

\smallskip
\noindent\emph{The two ends of the chain.}
Since $V_+$ is $1$-Lipschitz and $t\ge L/2\ge64g$, \eqref{eq:clock} gives
\begin{align*}
 A(t-g)&\ge t-g+\delta(L/2-g)\\
       &=t+(15-\delta)g\ge t+3g .
\end{align*}
By Lemma~\ref{lem:comparison}, $y$ is modified fast by $t-g$.
Propagation from $y$ fills $Q_r(y)$ by $t$, and the absence of modified
weak sites makes the entire cube fast. The last cube lies wholly in the
modified exterior at $t$, since its center is at distance $R$, $r<R/4$,
and occupation is confined to $Q_{R/2}(o)$.

Every walk in the union from the first cube to the last has a last
modified fast site. The remaining suffix is vacant and reaches the
exterior, so this site is a tip. Deleting the modified tips thus
separates the two cubes. Lemma~\ref{lem:cubes} yields
\begin{equation}\label{eq:many}
           J_+(t)\ge\frac{(2r+1)^{d-1}}{10d}>m .
\end{equation}
This holds for every $t$ satisfying \eqref{eq:eligible}. If $V_+$
reaches $L/2$ by $H-4g$, its integrand vanishes from that crossing
through $H-4g$ by \eqref{eq:many}. Otherwise $V_+(H-4g)<L/2$.
In either case $V_+(H)\le L/2+4g<L$. Together with $F_+$ this proves
$G_+$ on the event under consideration, giving \eqref{eq:coupled}.
\end{proof}

\section{A change of measure on exterior infections}\label{sec:likelihood}

Record a birth precisely when its target belongs to the exterior just
before the birth. Keep its time and its transmitting directed edge.
Write $b(s)$ for the number of active fast edges with head in $E(s-)$
just before time $s$. We first identify the law of this record.

\begin{lemma}[Exterior likelihood]\label{lem:likelihood}
The exterior record and the initial coloring determine $J$, $V_m$ and
$b$, and
\begin{equation}\label{eq:edges}
          J(s-)\le b(s)\le 2dJ(s-).
\end{equation}
Let $h$ be a positive fast rate multiplier bounded by $2$, determined
by the exterior record strictly before the time of evaluation, with the
switching rule allowed in Section~\ref{sec:construction}. On records
through $H$ the law with multiplier $h$ has density $Z_H(h)$ relative
to $P$, where $E_P Z_H(h)=1$ and
\begin{equation}\label{eq:density}
 Z_H(h)=
 \left(\prod_{\substack{s\le H\\\text{recorded fast birth at }s}}h(s)\right)
 \exp\left(-\int_0^H (h(s)-1)\lambda b(s)\dd s\right).
\end{equation}
\end{lemma}

\begin{proof}
The exterior decreases by inclusion, since every later infinite
connected vacant set was already connected and vacant earlier. A vacant
neighbor of the exterior belongs to the exterior. Consequently a birth
inside a finite vacant component changes neither the exterior nor any
edge entering it.

At a recorded birth delete the target from the old exterior and retain
the infinite component. This gives the new exterior by monotonicity.
Each colored neighbor of the new exterior was already a colored neighbor
of the old one or is the new target, whose color follows from the mark.
Induction from the initial coloring now recovers all edges entering the
exterior and the colors of their tails. Each tip contributes between one
and $2d$ such edges, which proves \eqref{eq:edges} and the measurability
assertions.

Given the full history at a recorded birth, the residual and new
thresholds on the exterior edges are independent unit exponentials.
Until the next recorded birth, their hazards depend only on the record
and elapsed time. Unrecorded births cannot interrupt these clocks or
add exterior edges. Hence the race law \eqref{eq:race} restricted to
exterior edges holds also conditional on the record alone.

For a fixed record the ratio of mark rates is $h(s)$ at a fast birth
and one at a weak birth. The total rate difference is
$(h(s)-1)\lambda b(s)$. Multiplying the density ratios, including the
last wait through $H$, gives \eqref{eq:density}. Positivity gives the
same possible marks under the two laws, and Lemma~\ref{lem:confinement}
makes finite records exhaustive under both. The density therefore has
mean one.
\end{proof}

We use two consequences of this formula. The first is an absolute
bound for an interval with many times of small $J$. The second retains
a factor of $P(F)$, which will be important when the probability of a
terminal tip is small.

\begin{proposition}[Uniform interval estimates]\label{prop:interval}
Assume \eqref{eq:interval}, and let $F,G,\varepsilon$ be as in
\eqref{eq:FG} and \eqref{eq:coupled}. Then
\begin{equation}\label{eq:absolute}
 P(F,\ V(H)\ge L)
 \le \left(\exp(2d\lambda\delta^2mL)-1\right)^{1/2}+\varepsilon .
\end{equation}
If $q\ge2$ is an integer with $q\delta\le1/4$ and
$L=4096d\lambda qmg^2$, then
\begin{equation}\label{eq:relative}
 P(F,\ V(H)\ge L)
 \le (1-\ee^{-1})P(F)+\exp(-q/2)+\varepsilon .
\end{equation}
For fixed $L,m,g,q$ as in the second assertion, \eqref{eq:relative}
also holds for $0\le H<L$.
\end{proposition}

\begin{proof}
Let $Z=Z_H(k)$ for the multiplier \eqref{eq:multiplier}. For an integer
$p\ge2$ with $(1+\delta)^p\le2$, evaluate $k^p$ by raising the value
of the rule on each record to the $p$th power. This is again a
multiplier of the kind in Lemma~\ref{lem:likelihood}. On the same record,
\begin{equation}\label{eq:powers}
 Z^p=Z_H(k^p)
       \exp\left(\int_0^H
          \bigl[k(s)^p-1-p(k(s)-1)\bigr]\lambda b(s)\dd s\right).
\end{equation}
The set where $k>1$ has length at most $L$ because the acceleration
stops when $V$ reaches $L$. On this set $b\le2dm$ by \eqref{eq:edges}.

For $p=2$ we have $(1+\delta)^2\le25/16$ and the integrand in brackets
is $(k-1)^2$. Thus $E_P Z^2\le\exp(2d\lambda\delta^2mL)$ by
normalization. Since $G$ is measurable on the record,
Proposition~\ref{prop:couple} and Cauchy--Schwarz give
\begin{align*}
 P(F,\ V(H)\ge L)&=P(F)-P(G)\\
 &\le E_P[(Z-1)\ind_G]+\varepsilon\\
 &\le (E_P Z^2-1)^{1/2}+\varepsilon ,
\end{align*}
which proves \eqref{eq:absolute}.

Under the additional hypotheses, $(1+\delta)^q\le\exp(q\delta)<2$.
For $0\le x\le\delta$,
\[
 0\le (1+x)^q-1-qx\le \exp(qx)-1-qx\le q^2x^2,
\]
since the second derivative of the exponential is at most $2$ on
$[0,1/4]$. Taking $p=q$ in \eqref{eq:powers} yields
\[
 E_P Z^q\le\exp(2d\lambda q^2\delta^2mL)=\exp(q/2).
\]
On $\{Z>\ee\}$ we have $Z\le\ee^{1-q}Z^q$. Truncating the likelihood
at $\ee$ in \eqref{eq:coupled} therefore gives
\begin{align*}
 P(F)&\le E_P[Z\ind_G]+\varepsilon\\
     &\le \ee P(G)+\ee^{1-q}E_P Z^q+\varepsilon\\
     &\le \ee P(G)+\exp(1-q/2)+\varepsilon .
\end{align*}
Solving for a lower bound on $P(G)$ and subtracting it from $P(F)$
gives \eqref{eq:relative}. If $H<L$, then $V(H)\le H<L$ and the
left side vanishes.
\end{proof}

\section{Integrated exterior contact}\label{sec:integral}

\begin{proof}[Proof of Theorem~\ref{thm:integral}]
Write $u=\alpha/(d-1)$, so $\theta=\alpha+2u$. In
\eqref{eq:interval} choose
\[
        m=16R^\alpha,\qquad g=8dr,\qquad
        H=K R^\theta,\qquad L=H/2 ,
\]
where $K$ is a large constant to be fixed. Then $r\asymp g\asymp R^u$,
so $r<R/4$ for large $R$ and $\delta=O(K^{-1}R^{u-\theta})$ tends to
zero. Since $\theta<1$, we have $H\le T$ eventually for each fixed $K$.
The exponent in \eqref{eq:absolute} satisfies
\[
       2d\lambda\delta^2mL=\frac{2048d\lambda mg^2}{L}
                         \le\frac{C_0}{K},
\]
with $C_0$ independent of $K,R$. Fix $K$ so that
$(\exp(C_0/K)-1)^{1/2}\le1/32$. For large $R$, $\varepsilon\le1/32$,
so Proposition~\ref{prop:interval} gives a bound of $1/16$ in
\eqref{eq:absolute} uniformly in the initial coloring supported in
$Q_{R/4}(o)$.

In the original process take $N=\lfloor T/H\rfloor$ consecutive
intervals with endpoints $t_i=iH$, $0\le i\le N$. For $1\le i\le N$
let $B_i$ be the event
\[
 \left\{\occ(t_{i-1})\subset Q_{R/4}(o),\ J(t_i)>0,\,
          V_m(t_i)-V_m(t_{i-1})\ge H/2\right\}.
\]
Restarting at $t_{i-1}$ gives
\begin{equation}\label{eq:conditional}
       \PP(B_i\mid\cF_{t_{i-1}})\le 1/16 .
\end{equation}
Indeed, if the support condition fails, this conditional probability
is zero. Otherwise the uniform interval estimate applies.

Let $U_R$ denote the event on the left of \eqref{eq:integral}. On
$D\cap U_R$ the integral extends to $T$, and every interval ends with
a tip by \eqref{eq:reach}. For each $i$ for which $B_i$ fails,
$J>m$ for more than half the interval. Its contribution to the
integral is at least $mH/2=8R^\alpha H$. Thus the number of failures
is at most
\[
        \frac{TR^\alpha}{8R^\alpha H}
        =\frac{T}{8H}<\frac{N+1}{8}\le\frac N2
\]
for $N\ge1$. For any prescribed $j$ indices, condition at the start
of the last of their intervals. All earlier events are then known,
so iteration of \eqref{eq:conditional} bounds their joint probability
by $16^{-j}$. Taking a union over sets of $\lceil N/2\rceil$ indices
gives
\[
       \PP(D\cap U_R)\le 2^N16^{-N/2}=2^{-N}.
\]
For large $R$, $N\ge(a/(2K))R^{1-\theta}$. Adding the bound on
$\PP(D^c)$ from Lemma~\ref{lem:confinement} proves \eqref{eq:integral},
after increasing $C$ for bounded radii. Finally,
$\eta\le1-\beta<1-\theta$.
\end{proof}

\section{Occupation time with few tips}\label{sec:time}

For comparison, taking $H=T$, $m=R^\alpha$, $L=R^\gamma$ and $g=8dr$
in \eqref{eq:absolute} already gives the polynomial estimate of
Theorem~\ref{thm:time}. Indeed $g\asymp R^{\alpha/(d-1)}$, so
$\delta\to0$, $L\le T$ for large $R$, and
\[
        2d\lambda\delta^2mL=O(R^{\theta-\gamma})=o(1).
\]
The square root in \eqref{eq:absolute} is $O(R^{-(\gamma-\theta)/2})$.
By \eqref{eq:reach} it suffices to add $\PP(D^c)$, which, like
$\varepsilon$, decays faster than any inverse power of $R$.
To get the stretched exponential estimate we divide the accumulated
time $V_m(T)$ into smaller increments.

\begin{proof}[Proof of Theorem~\ref{thm:time}]
Set $m=R^\alpha$, $u=\alpha/(d-1)$ and take $r$ from
\eqref{eq:interval}. For large $R$ choose
\[
 \begin{gathered}
   q=\lfloor R^\xi\rfloor,\qquad g=8dr+q,\qquad
   K=4096d\lambda,\\
   L=Kqmg^2,\qquad \delta=32g/L,\qquad
   n=\lfloor R^\gamma/L\rfloor .
 \end{gathered}
\]
Since $r=O(R^u)$ with $u<1$, we have $r<R/4$ for large $R$. Also
$q\ge2$ and
$q\delta=32/(Kmg)\le1/4$. The choice of $\xi$ ensures that
\begin{equation}\label{eq:balance}
 qL=Kq^2mg^2
    =O\bigl(R^{2\xi+\theta}+R^{4\xi+\alpha}\bigr)
    =O(R^\gamma).
\end{equation}
Indeed $g^2=O(R^{2u}+q^2)$ and $\theta=\alpha+2u$.
Consequently $L\le T$ eventually and $n\ge c q$. Since $g\ge q$
and $\log R=o(q)$, the error $\varepsilon$ in \eqref{eq:coupled}
is at most $C\exp(-cq)$. By \eqref{eq:relative} we obtain, uniformly
over all colorings supported in $Q_{R/4}(o)$ and all $0\le H\le T$,
\begin{equation}\label{eq:contraction}
 P\bigl(F_H,\ V_m(H)\ge L\bigr)
 \le (1-\ee^{-1})P(F_H)+C\exp(-cq).
\end{equation}

In the original process retain the terminal event $F_T=\{J(T)>0\}$.
For integers $j\ge0$ put
\begin{align*}
 \sigma_j&=\inf\{t\ge0:V_m(t)\ge jL\},\qquad S_j=\sigma_j\wedge T,\\
 D_j&=\{\sigma_j\le T,\ \occ(S_j)\subset Q_{R/4}(o)\},\qquad
 p_j=\PP(D_j\cap F_T).
\end{align*}
Continuity, monotonicity and adaptedness of $V_m$ make $\sigma_j$ and
$S_j$ stopping times. We have $D_j\in\cF_{S_j}$ and $V_m(S_j)=jL$ on
$D_j$. Also $D_{j+1}\subset D_j$ by permanence of occupation. On
$D_{j+1}$ at least $L$ further units of time with $J\le m$ have accrued
between $S_j$ and $T$. Dropping the support condition at $S_{j+1}$
therefore gives
\begin{equation}\label{eq:restart}
 p_{j+1}\le
 \EE\left[\ind_{D_j}
   \PP\bigl(F_T,\ V_m(T)-V_m(S_j)\ge L\mid\cF_{S_j}\bigr)\right].
\end{equation}
On $D_j$ restart at $S_j$ as in Section~\ref{sec:construction}. The
remaining horizon $H=T-S_j$ is known given $\cF_{S_j}$. The occupation
time of the restarted process through $H$ is $V_m(T)-V_m(S_j)$ and
its terminal contact event is precisely $F_T$. Applying
\eqref{eq:contraction} in \eqref{eq:restart} yields
\begin{align*}
 p_{j+1}
 &\le (1-\ee^{-1})\EE\left[\ind_{D_j}\PP(F_T\mid\cF_{S_j})\right]
        +C\exp(-cq)\\
 &=(1-\ee^{-1})p_j+C\exp(-cq).
\end{align*}
Keeping the terminal time fixed is what gives the factor $p_j$ here.
Summing the geometric series and using $p_0\le1$, we obtain
\[
      p_n\le \exp(-n/\ee)+\ee C\exp(-cq).
\]
On $D$ the event in \eqref{eq:time} implies $D_n$ since $nL\le R^\gamma$,
and implies $F_T$ by \eqref{eq:reach}. Its probability is thus at most
$p_n+\PP(D^c)$. Lemma~\ref{lem:confinement}, $n\ge cq$ and
$q\ge R^\xi/2$ prove \eqref{eq:time} for large $R$. Increasing $C$
covers the remaining positive integer radii.
\end{proof}

\section{The number of fast infections}

Let $M(t)$ count fast transmissions through time $t$ whose target was
in the exterior immediately before transmission. Write $N_f(t)$ for
the total number of fast sites at $t$, including the seed.

\begin{corollary}\label{cor:births}
Under \eqref{eq:parameters}, for $Y=M$ and for $Y=N_f$,
\begin{equation}\label{eq:births}
 \PP\left(\tau_R<\infty,\,
      Y(T\wedge\tau_R)\le\frac{\lambda a}{4\log 2}R^{1+\alpha}\right)
 \le C\exp\bigl(-cR^{1-\theta}\bigr),
\end{equation}
where $c,C>0$ depend only on $d,\lambda,\alpha$.
\end{corollary}

\begin{proof}
Let $B_R$ be the event in \eqref{eq:births} for $Y=M$, and let $U_R$
be the event in \eqref{eq:integral}. On $B_R\cap D\cap U_R^c$ we have
$\tau_R>T$ and
\[
        \int_0^T b(s)\dd s\ge\int_0^T J(s)\dd s>aR^{1+\alpha}
\]
by \eqref{eq:edges}, since jump times have measure zero. Evaluating
\eqref{eq:density} at the constant multiplier $1/2$ and deterministic
time $T$ gives, on this event,
\[
 \log Z_T(1/2)
 =-(\log 2)M(T)+\frac{\lambda}{2}\int_0^T b(s)\dd s
 \ge\frac{\lambda a}{4}R^{1+\alpha}.
\]
By normalization and Markov's inequality,
\[
       \PP(B_R)\le\PP(D^c)+\PP(U_R)
                      +\exp\bigl(-\lambda aR^{1+\alpha}/4\bigr).
\]
Lemma~\ref{lem:confinement} and Theorem~\ref{thm:integral} give the
claim for $M$. Each counted birth adds a distinct permanent fast site,
so $N_f(t)\ge1+M(t)$.
\end{proof}

\section{Discussion}

The restriction $\theta<1$ comes from fitting many intervals of length
comparable to $m^{(d+1)/(d-1)}$ into a time of order $R$. At
$m=R^{(d-1)/(d+1)}$ a single such interval already has length of order
$R$. It would be useful to determine the typical order of the time
spent below a given number of tips on trajectories that reach distance
$R$. In particular, the two terms in \eqref{eq:balance} reflect the
costs of crossing a cube and of making the crossing estimate uniform
with exponentially small error. The argument gives no matching lower
bound for the probability in \eqref{eq:time}.

The separation argument counts tips without locating them along the
exterior. Many tips can occur in several distant groups, and the
estimates give no upper bound on the chance that the weak infection
continues to grow between such groups. Whether unequal rates preclude
coexistence for every rate ratio in higher dimensions remains a separate
question.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}